\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[left=31mm,right=31mm,top=28mm,bottom=28mm,headheight=24pt,headsep=9mm,footskip=12mm]{geometry}
\usepackage{fancyhdr,tikz,caption,titlesec,enumitem}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{192D45}
\definecolor{sea}{HTML}{006960}
\definecolor{rust}{HTML}{A3411F}
\definecolor{shade}{HTML}{E0F2EF}
\definecolor{cream}{HTML}{FBEDE4}
\definecolor{muted}{HTML}{4C6278}
\definecolor{faint}{HTML}{CCDAE3}
\tikzset{flow/.style={-{Stealth[length=2.1mm,width=1.45mm]},semithick,ink},
  branch/.style={-{Stealth[length=2.1mm,width=1.45mm]},thick,sea},
  go/.style={circle,draw=ink,text=ink,fill=white,inner sep=1.5pt,minimum size=7.1mm,semithick},
  note/.style={font=\sffamily\footnotesize,text=muted},
  hd/.style={font=\sffamily\small\bfseries,text=ink}}
\hypersetup{pdftitle={A Geometry of Proof},pdfauthor={Mingli Yuan},
 pdfsubject={Implication, descent and dual observation},
 pdfkeywords={arXiv math.LO, cs.LO, MSC2020 03F07, 03F20, 03B05, 20B25, proof graphs, equivariance, dual observation, cyclic proofs, finite memory, proof complexity},
 colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea}
\renewcommand{\headrule}{\hbox to\headwidth{\color{faint}\leaders\hrule height .5pt\hfill}}
\fancypagestyle{first}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{}{}
\titlespacing*{\section}{0pt}{2ex plus .4ex minus .2ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{1.4ex plus .3ex minus .2ex}{.65ex}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F_p}
\newcommand{\NN}{\mathbb N}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\Err}{\operatorname{Err}}

\newcommand{\Sstep}{\mathsf S}
\newcommand{\Cstep}{\mathsf C}
\newcommand{\ex}[1]{\par\smallskip\noindent\textbf{\textcolor{ink}{#1.}}\enspace}
\newcommand{\nextsec}[2]{\clearpage\section{#1}\label{#2}}
\newcommand{\lasthead}[1]{\phantomsection\addcontentsline{toc}{section}{#1}\section*{#1}}
\selectfont
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\title{A Geometry of Proof}
\author{Mingli Yuan}
\date{19 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
\thispagestyle{first}
\begin{center}
{\fontsize{26}{29}\selectfont\bfseries\color{ink}\@title\par}
\vspace{3pt}
{\large\itshape Implication, descent and dual observation\par}
\vspace{8pt}
{\large\href{https://orcid.org/0000-0002-6202-5671}{\@author}\par}
\end{center}}
\makeatother
\renewenvironment{abstract}{\begin{quotation}\small\noindent\textbf{Abstract.}\space\ignorespaces}{\end{quotation}}
\begin{document}
\maketitle
\begin{abstract}
Two branches arrive at the same goal. When can they share the rest of a proof? We study finite proof graphs with symmetries of rules and premise occurrences. A rank on counterexamples justifies recursive returns. We reduce minimum graph size to a finite choice of stabilizers and rules. For splits and choices indexed by linear forms over a prime field, we obtain an exact formula. Three quantities agree at every cut. They count vertices of an equivariant proof, states of an observer answering questions about one world, and states of a dual observer translating tests of answers back into tests of readings. If \(d\) dependency intervals cross the cut, each minimum is \(p^d\). All cuts can be optimized at once, even against nonlinear competitors. The two directions can have different numbers of strategies. We then characterize the finite abelian groups for which all three widths always agree. A 32-world example separates the three total costs.
\end{abstract}
{\small\noindent\textbf{arXiv subjects.} Primary math.LO (Logic). Secondary cs.LO (Logic in Computer Science).\par
\par}

\section{One goal, two continuations}\label{intro}
Suppose a case distinction has two branches, called \(0\) and \(1\). Both lead to the very same goal \(B\). At \(B\) there are two ways to finish, called \(r_0\) and \(r_1\). A symmetry interchanges the branches and also interchanges the two rules. It leaves \(B\) unchanged.

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[hd] at (2.7,1.1) {Keep both occurrences};
\node[hd] at (10,1.1) {Identify the two goals};
\draw[faint] (6.6,-.99)--(6.6,1.3);
\node[go] (l) at (.35,0) {$A$};
\node[go] (r) at (7.65,0) {$A$};
\node[go,draw=rust,fill=cream] (m) at (10.1,0) {$B$};
\foreach \i/\y in {0/.56,1/-.56}{
   \node[go,draw=sea,fill=shade] (b\i) at (2.8,\y) {$B$};
   \node[go] (f\i) at (5.1,\y) {$C$};
   \draw[branch] (l) -- node[note,fill=white,inner sep=1pt] {\(\i\)} (b\i);
   \draw[branch] (b\i) -- node[fill=white,inner sep=1.5pt,text=sea] {\(r_{\i}\)} (f\i);
}
\draw[flow] (r) to[bend left=31] node[note,above] {$0$} (m);
\draw[flow] (r) to[bend right=31] node[note,below] {$1$} (m);
\node[go] (end) at (12.55,0) {$C$};
\draw[flow,dashed,rust] (m) --node[fill=white,inner sep=2pt] {\(r_{?}\)} (end);
\end{tikzpicture}\par\captionof{figure}{The symmetry interchanges top and bottom. On the left it preserves the whole proof. On the right the shared vertex would have to choose a rule fixed by the interchange. Neither rule is fixed.}\label{fig:fork}\par\endgroup\medskip

The two occurrences of \(B\) can each be proved. We can even choose the proofs coherently, using \(r_i\) after branch \(i\). Yet merging the occurrences destroys that possibility. How much of the route into a goal must a proof remember?

We start with directed error \cite{logic} and the exchange of an observer with a test \cite{centers,cayley,moving}. Sections~\ref{descent}--\ref{orbits} give two tests for sharing, one for fixed evidence and one allowing a change of proof. Theorems~\ref{t:width} and~\ref{t:dual} identify its exact cost from opposite ends of a proof. Sections~\ref{tablecut}--\ref{evaluation} determine which conclusions survive without linearity.
\nextsec{Implication as a directed distance and a map}{imp}
Let \(\Omega\) be finite, with strictly positive weights of sum one. Write \(\mu\) for their measure. A proposition is a subset of \(\Omega\). For \(A,B\subseteq\Omega\) let
\[
 d(A,B)=\mu(A\triangle B),\qquad H(A)=d(\varnothing,A),\qquad
 \Err(A,B)=A\setminus B .
\]
As in \cite[Proposition 1]{logic}, the directed error is
\begin{equation}\label{eq:error}
 \varepsilon(A,B)=\mu(\Err(A,B))
 =\tfrac12\bigl(H(A)+d(A,B)-H(B)\bigr).
\end{equation}
Indeed only coordinates with pattern \(0,1,0\) on \(\varnothing,A,B\) pay twice. Thus \(A\models_\Omega B\) precisely when \(A\) lies in the metric interval from falsehood to \(B\). In the five-world experiment of \cite{logic}, \(P=\{c,e\}\) and \(Q=\{b,e\}\). The change in truth count is zero. The error set singles out \(c\).

\subsection*{What it costs to pass through an intermediate assertion}
A counterexample to \(A\Rightarrow C\) refutes one of \(A\Rightarrow B\) and \(B\Rightarrow C\), according to its value at \(B\). The two local error sets are disjoint. Some local failures disappear at the endpoints. In fact
\begin{equation}\label{eq:detour}
 \varepsilon(A,B)+\varepsilon(B,C)-\varepsilon(A,C)
 =d\bigl(B,[A,C]\bigr).
\end{equation}
Here distance to a set means the minimum distance to one of its points. In a Boolean cube the interval fixes every coordinate where \(A,C\) agree and leaves all others free. Both sides of \eqref{eq:detour} count precisely the patterns \(010,101\) on \(A,B,C\). The right side is the weight that must be changed to put \(B\) on a shortest path.

\subsection*{What moves when we assume a premise}
Fix \(A\) and let the consequent vary. The material conditional acts as
\[
  \Pi_A(B)=\neg A\cup B .
\]
It sends \(B\) to the face \([\neg A,\Omega]\) by setting the coordinates outside \(A\) to one. It is the unique gate onto this face. For every \(D\) on the face,
\[
 d(B,D)=d(B,\Pi_A(B))+d(\Pi_A(B),D).
\]
The two changes use disjoint coordinates, and taking \(D\) equal to either of two candidate gates proves uniqueness. In particular
\[
 d(\Pi_A(B),\Omega)=\varepsilon(A,B),\qquad
 \Pi_A\Pi_C=\Pi_{A\cap C},\qquad g\Pi_A(B)=\Pi_{gA}(gB).
\]
The last identity holds for all permutations of worlds. A permutation is an isometry precisely when it preserves the weights, as one sees on singletons.

A directed loop of valid entailments collapses to equality in this cube. A loop of proof steps can still carry information. To see what can travel along a loop, we first consider what an observer can recover from a test.

\nextsec{Dual observation}{incidence}
A world \(w\) tests every proposition. Conversely a proposition \(A\) tests every world. The same bit can be read as a coordinate of either object.
\[
 [w\in A]=[A\in\mathcal H_w],\qquad \mathcal H_w=\{B\subseteq\Omega:w\in B\}.
\]
The set \(\mathcal H_w\) and its complement are convex for metric intervals. Conversely, a half-space of the cube containing \(\Omega\) and excluding \(\varnothing\) is some \(\mathcal H_w\). It is upward closed and closed under intersection by interval convexity. Each complementary pair must be separated, since its interval is the whole cube. At least one singleton belongs to the half-space, or the intersection of all singleton complements would put \(\varnothing\) in it. Two different singletons cannot both belong.

\subsection*{Which side moves?}
For a map \(f:X\to Y\) and a test \(A\subseteq Y\), evaluating \(A\) at \(f(w)\) gives the same bit as evaluating the pullback \(f^{-1}A\) at \(w\). For permutations and for the Lorentz action in \cite[\S2.2]{centers}, the two forms of this rule are
\begin{equation}\label{eq:dualtest}
 [g^{-1}w\in A]=[w\in gA],\qquad
 \langle g^{-1}x,N\rangle=\langle x,gN\rangle .
\end{equation}
The Hecke group \(\Gamma_4\) in the coordinates of \cite{cayley} preserves the Lorentz pairing \(HH'-XX'-YY'\), giving the second identity. Moving the frame by \(g\) sends the coordinates of a fixed point to \(g^{-1}x\). Equivalently we move the test normal by \(g\).

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[hd] at (2.7,1.25) {Move the point or the test};
\node[ink] (x) at (.65,.52) {$w$};
\node[ink] (y) at (4.78,.52) {$g^{-1}w$};
\node[ink] (p) at (.65,-.72) {$gA$};
\node[ink] (q) at (4.78,-.72) {$A$};
\draw[flow] (x)--node[above,note] {$g^{-1}$} (y);
\draw[branch] (q)--node[below,note] {$g$} (p);
\draw[muted,densely dotted,thick] (x)--(p) (y)--(q);
\node[sea] at (2.7,-.11) {\(\mathbf 1_{gA}(w)=\mathbf 1_A(g^{-1}w)\)};
\draw[faint] (6.12,-1.22)--(6.12,1.46);
\node[hd] at (9.6,1.25) {The five worlds};
\foreach \i/\l/\p/\q in {0/a/0/0,1/b/0/1,2/c/1/0,3/d/0/0,4/e/1/1}{
\node[ink] at (8.08+\i,.6) {\(\l\)};
\node[ink] at (8.08+\i,-.03) {\(\p\)};
\node[ink] at (8.08+\i,-.68) {\(\q\)};}
\node[sea] at (7.1,-.03) {\(P\)};
\node[sea] at (7.1,-.68) {\(Q\)};
\draw[faint] (6.82,.3)--(12.47,.3);
\draw[sea,semithick] (9.08,-.03) circle (6.5pt) (10.08,-.68) circle(6.5pt);
\draw[sea,densely dashed] (9.3,-.18)--(9.86,-.53);
\end{tikzpicture}\par\captionof{figure}{Two readings of the same incidence. In the right panel \(g\) exchanges \(b,c\), hence \(gP=Q\). Reading \(P\) at \(g^{-1}c=b\) and \(Q\) at \(c\) gives zero in both cases.}\label{fig:dual}\par\endgroup\medskip

\ex{A single test can lose the direction}
Take \(N=(1,1,-1)\), \(b=(3,-2,-2)\), \(c=(3,2,2)\). Both wall readings are three. The predicates \(P=[X>0]\), \(Q=[Y<0]\) give opposite failures. Rotating the normal to \((1,1,1)\) gives \(7\) at \(b\) and \(-1\) at \(c\). It distinguishes them.

For a chain of maps the tests pull back in reverse order. A proof may forget parts of a reading. Section~\ref{back} asks how much a test must remember on its way back, even when several pullbacks represent the same test on all worlds.

\nextsec{What a step must carry}{typed}
A proof step has a conclusion and a family of premises. Evidence flows from the premises to the conclusion. A challenge to the conclusion travels in the other direction. Both movements require more than the name of an operation.

\subsection*{A join must preserve the middle formula}
Write \(W(x_1\cdots x_n)=x_1\to(\cdots\to(x_n\to Z))\), with \(W(\varnothing)=Z\) for the empty word. Use three operations on equivalences.
\begin{itemize}
\item \(E\) exchanges two distinct initial letters or contracts an initial double letter.
\item \(L\) prefixes both sides by the same letter.
\item \(J\) joins two equivalences at a literally identical middle formula.
\end{itemize}
These are sound by the identities for \(\Pi\) and transitivity. The postorder record \(E\,L\,E\,J\) has enough inputs at every step. The first two steps can give
\[
 W(ABB)\ \longleftrightarrow\ W(AB)
\]
by contracting \(BB\) and prefixing \(A\). The third step can exchange \(AB\) to \(BA\), and the join succeeds. It could also contract \(BBA\) to \(BA\). The final output word would still be \(BA\), but \(W(AB)\) and \(W(BBA)\) do not match at the join. Their semantic equality needs a proof of its own.

If \(M(x,y)\) is the set of labelled witnesses for a first segment and \(N(y,z)\) for a second, all witnesses for their join form the disjoint union
\[
 (M\cdot N)(x,z)=\coprod_y M(x,y)\times N(y,z).
\]
The tag \(y\) and the two witnesses are exactly the data of the join. Keeping only nonemptiness gives ordinary relational composition.

\subsection*{One test for all witness predicates}
Let \(R\subseteq X\times Y\) describe allowed changes of assignment. Write
\(E_R Q=\{x:\exists y\in Q,\ xRy\}\). Suppose that \(V\subseteq X\) and \(W\subseteq Y\) are the sets where two implications fail. We have the equivalences
\begin{align*}
 &\bigl[\ \text{for every }Q\subseteq Y,\quad Q\subseteq Y\setminus W
                    \ \Longrightarrow\ E_R Q\subseteq X\setminus V\ \bigr]\\
 & \Longleftrightarrow\quad E_R(Y\setminus W)\subseteq X\setminus V\qquad\Longleftrightarrow\qquad R[V]\subseteq W.
\end{align*}
For the first equivalence test the largest allowed \(Q\) and use monotonicity. For the second, a violation on either side is a pair \(xRy\) with \(x\in V,\ y\notin W\). This is a universal condition on possible witnesses. In the next section a single continuation of a challenge will suffice.

\nextsec{Recursive refutation by descent}{descent}
Let a finite set of goals \(v\) be given. Each goal has a set \(B_v\) of possible counterexamples and a rank \(\rho_v:B_v\to\NN\), where \(0\in\NN\). The sets may be infinite. A proof of the goal must establish \(B_v=\varnothing\).

At \(v\) we choose a rule \(r\in R_v\). Each premise occurrence \(i\in I_r\) has a target \(t(r,i)\) and a mark \(\delta(r,i)\in\{0,1\}\). Both sets of choices are finite. Two occurrences may have the same target. A local justification must show
\begin{equation}\label{eq:local}
 \forall b\in B_v\quad\exists i\in I_r\quad\exists b'\in B_{t(r,i)}\qquad
 \rho_{t(r,i)}(b')+\delta(r,i)\le \rho_v(b).
\end{equation}
One may specify which pairs \(b,b'\) are allowed in this condition. A rule with no premises closes the goal and requires a proof of emptiness. These justifications are part of the mathematics of an instance. A mark alone proves nothing.

A \emph{proof graph} has a distinguished root. Each vertex carries a goal and one rule at that goal, with one outgoing edge per premise occurrence, pointing to a vertex of the prescribed goal. Only reachable vertices count. We require a finite graph in which every directed cycle contains a strict edge (\(\delta=1\)). Call the other edges weak. We follow the arrows from conclusion to premises.

\begin{proposition}[Descent]\label{p:descent}
Every such graph with locally justified rules proves its root goal.
\end{proposition}
\begin{proof}
The weak edges form a directed acyclic graph. Let \(l(z)\) be the longest weak path length starting at vertex \(z\) and \(L=\max_z l(z)\). A challenge \(b\) at \(z\) has potential
\[
  (L+1)\rho_{v(z)}(b)+l(z).
\]
By \eqref{eq:local} some outgoing edge carries it to a challenge of smaller potential. A weak step decreases \(l\). A strict step pays for any increase of \(l\). A challenge of least potential is therefore impossible.
\end{proof}

\ex{A logical example}
For formulas built from atoms and implication, define \(x\preceq_p y\) by \(x(p)\le y(p)\) on valuations. Define
\[
 x\preceq_{U\to V}y\quad\Longleftrightarrow\quad
 y\preceq_U x\ \text{ and }\ x\preceq_V y .
\]
We claim \(x\preceq_F y\) implies \(x(F)\le y(F)\). A bad implication is true at \(x\) and false at \(y\), so \(y(U)=1,\ y(V)=0\). Either \(x(U)=0\), giving a bad \(U\) with the valuations reversed, or \(x(V)=1\), giving a bad \(V\) in the original order. Atoms close. Both returns to the same claim decrease formula size. Omitting the reversal would already fail for \(p\to q\) on \(00,10\).

This one-rank condition is a special case of descent reasoning. General cyclic systems can require a choice of progressing trace along each infinite path \cite{cyclic}.
\nextsec{Local transport and global symmetry}{sym}
Let a finite group \(G\) act on goals, rules and premise occurrences, preserving targets and marks. Thus \(r\in R_v\) goes to \(gr\in R_{gv}\) and \(i\in I_r\) to \(gi\in I_{gr}\). Local justifications travel with their rules. The root goal \(v_0\) is fixed. An \emph{equivariant proof} carries an action on its vertices fixing the root and satisfying
\begin{equation}\label{eq:eq}
 v(gz)=gv(z),\quad r(gz)=gr(z),\quad
 c(gz,gi)=g c(z,i),
\end{equation}
where \(c(z,i)\) denotes the child at occurrence \(i\). This is a condition on the chosen evidence, stronger than invariance of the conclusion.

\subsection*{One choice must survive all returns}
Suppose candidates \(W_x\) over a finite \(G\)-set \(X\) are transported by the action. A coherent choice is a section \(s\) with \(s(gx)=g s(x)\). Write \(G_x\) for the stabilizer of \(x\) and \(W^H\) for the points fixed by every member of \(H\). Choosing one representative per orbit gives
\begin{equation}\label{eq:section}
 \{\text{coherent sections}\}\ \simeq\ \prod_{[x]\in G\backslash X}W_x^{G_x}.
\end{equation}
Indeed a chosen value must be fixed by every return to \(x\). Conversely \(s(gx)=gw\) is well defined for \(w\in W_x^{G_x}\), since \(gx=hx\) implies \(h^{-1}g\in G_x\).

Take the vertices of a triangle together with its two orientations. Permutations act on vertices in the usual way and odd permutations interchange the orientations.

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (b) at (0,-.87); \coordinate(c) at (1.27,1.19); \coordinate(d) at (2.54,-.87);
\draw[semithick,sea,fill=shade] (b)--(c)--(d)--cycle;
\foreach \pt/\pos in {b/below left,c/above,d/below right}{
\fill[sea] (\pt) circle(2.3pt)node[ink,\pos,inner sep=2pt] {$\pt$};}
\draw[flow,rust] (1.60,-.15) arc[start angle=0,end angle=300,radius=.33];
\node[rust] at (1.27,-.15) {$+$};
\draw[faint] (3.38,-1.49)--(3.38,1.51);
\foreach \x/\name in {7.4/b,8.5/c,9.6/d,11.2/+,12.3/-}{\node[ink] at (\x,1.36) {\(\name\)};}
\draw[faint] (4,1.1)--(12.8,1.1);
\foreach \i/\lab in {0/\mathrm{id},1/(b\,c),2/(b\,d),3/(c\,d),4/\text{rotations}}{
 \node[anchor=west,ink] at (4.05,.84-.48*\i) {$\lab$};
 \foreach \x in {7.4,8.5,9.6,11.2,12.3}{\draw[faint] (\x,.84-.48*\i) circle (2.15pt);}
}
\foreach \i/\x in {0/7.4,0/8.5,0/9.6,1/9.6,2/8.5,3/7.4}{\fill[sea] (\x,.84-.48*\i) circle(2.5pt);}
\foreach \y in {.84,-1.08}{\foreach \x in {11.2,12.3}{\fill[rust] (\x,\y) circle(2.5pt);}}
\end{tikzpicture}\par\captionof{figure}{A dot marks a fixed candidate. The two rotations through a third of a turn have the same row. Every single permutation has a fixed point. No column works for all permutations.}\label{fig:tri}\par\endgroup\medskip

Here \(\forall g\,\exists w\ (gw=w)\) holds and \(\exists w\,\forall g\ (gw=w)\) fails. Forgetting the particular candidate and retaining just its kind, vertex or orientation, leaves two fixed labels. Neither label lifts to a fixed witness.

\ex{Where sharing fails}
Let \(H\) fix a vertex of the proof. It must fix the selected rule. For a child reached through occurrence \(i\), only \(H_i=\{h\in H:hi=i\}\) must fix that child. Identifying two children can enlarge the stabilizer. Figure~\ref{fig:fork} shows how an enlarged stabilizer can remove both available rules.

\nextsec{Can these two occurrences be merged?}{merge}
First fix the proof, including its choice of rules. Unfold it from the root by following the premise occurrences. The resulting tree can be infinite. A vertex records more than a goal. It determines the whole labelled tree that will be seen from that point on.

\subsection*{Pull a later distinction back to the present}
Let \(Z\) be the vertices. Give every occurrence a name \(e=(r,i)\) including its rule. The corresponding child map \(c_e\) is defined on vertices using \(r\). For a test \(U\subseteq Z\) its pullback is
\[
 e^*U=\{z:r(z)=r,\ c(z,i)\in U\}.
\]
Begin with all tests of the form \(\{z:v(z)=v,\ r(z)=r\}\). Close under \(e^*\) for every occurrence. Two vertices agree on these tests if and only if following any finite word of named occurrences is either impossible from both or ends with identical goal and rule labels. This follows by pulling the final label test back through the word, last edge first.

\begin{theorem}[Sharing a fixed derivation]\label{t:merge}
Identify vertices that agree on every pulled-back test. This gives the smallest proof graph with the given labelled unfolding. The quotient preserves equivariance and the condition that every cycle makes progress.
\end{theorem}
\begin{proof}
Equivalent vertices have the same goal and rule. Their corresponding children agree on each test \(U\), since the parents agree on \(e^*U\). Hence the edges on classes are well defined. Transport by \(g\) takes \(e^*U\) to \((ge)^*(gU)\). All translated tests are present, so the action descends to the quotient.

A weak cycle in the quotient could be followed indefinitely from any representative of its first class, using the specified occurrences. This would give an infinite weak path in the original finite graph. Thus the quotient is still a proof.

Distinct classes differ on a finite test. In any graph with the same unfolding, follow a root path to a representative of each class. Two paths distinguished by a later test cannot end at the same vertex. This gives the lower bound.
\end{proof}

This is deterministic bisimulation minimization \cite{rutten} applied to a proof with named occurrences. Begin by grouping equal labels. Refine a group whenever children at some occurrence lie in different groups. With \(N\) vertices at most \(N-1\) strict refinements are possible. Each split provides a distinguishing test.

\ex{A distinction arbitrarily far away}
Insert \(h\) identical unary stages on both branches before the rule choice of Figure~\ref{fig:fork}. The first differing rule now lies \(h\) steps beyond the two entries. Pulling its label test back \(h\) times separates those entries. Testing only the goal at entry would allow an invalid merger. We next allow the rules themselves to change.

\nextsec{An exact reduction to orbits}{orbits}
Theorem~\ref{t:merge} preserves a particular unfolding. We now minimize over all proofs of the root goal, counting vertices before quotienting by symmetry. Fix the finite rule system of Sections~\ref{descent}--\ref{sym}. A \emph{type} is a pair \((v,H)\) with \(H\le G_v\), up to \((v,H)\mapsto(gv,gHg^{-1})\). It represents an orbit of \([G:H]\) vertices. At its representative choose the following data.

\begin{enumerate}
\item A rule \(r\in R_v^H\).
\item For each \(H\)-orbit of premise occurrences choose one representative \(i\), a selected type \((w,K)\) and a coset \(aK\in G/K\) satisfying
\begin{equation}\label{eq:coset}
  aw=t(r,i),\qquad H_i\ \le\ aKa^{-1}.
\end{equation}
\end{enumerate}
Draw an arrow to that type carrying the mark of \(i\). Require that the type \((v_0,G)\) be selected and that the weak arrows on types have no directed cycle.

\begin{theorem}[Minimum size]\label{thm:orbit}
The minimum size of an equivariant proof equals
\[
 \min_{\text{admissible selections }D}\ \sum_{(v,H)\in D}[G:H].
\]
Each type need occur at most once. An empty range of selections gives \(+\infty\).
\end{theorem}
\begin{proof}
Given a selection, put a copy of \(G/H\) over each type. Its base coset has goal \(v\) and rule \(r\). For the chosen occurrence \(i\), assign \(hi\) the child \(haK\) for \(h\in H\). Condition \eqref{eq:coset} makes this independent of the choice of \(h\) and gives the correct goal. Translate the data to all cosets. Any weak cycle would project to a weak closed walk. Discard unreachable vertices, a union of orbits.

Conversely take a proof. Its vertex orbits have the displayed data, possibly with repeated types. The length \(l\) of Section~\ref{descent} is constant on each orbit. For each type retain an orbit of least \(l\), choosing the original root orbit for the root type if it is a minimizer. Redirect every target in a discarded orbit to its image under a goal-preserving equivariant bijection onto the retained orbit. Such a bijection exists by the definition of type. Keep the rules and outgoing edges of the retained sources, with these redirections.

Every weak edge still ends at strictly smaller \(l\) than its source. Strict edges need no comparison of \(l\). If the original root disappeared, the retained copy of its type is a fixed vertex of goal \(v_0\) and can serve as root. The resulting orbit data are admissible and cost at most the original size.
\end{proof}
The coset test is the usual condition for mapping a transitive group set into another one. The extra point here is that the same reduction works in the presence of recursive returns. Redirecting to an arbitrary copy can create a weak cycle.
\nextsec{A proof with a prescribed order of cases and choices}{schedule}
We now solve a family of instances of Theorem~\ref{thm:orbit}. Fix a prime \(p\), a finite-dimensional vector space \(G\) over \(\FF\) acting by its additive group, and its dual \(G^*\). A schedule consists of \(m\) steps. Step \(j\) carries a nonzero linear form \(a_j\in G^*\) and is of one of two kinds.
\begin{itemize}
\item \(\Sstep(a_j)\), a \emph{split}. One rule has \(p\) premise occurrences \(b\in\FF\). All must be proved. The action sends occurrence \(b\) to \(b+a_j(g)\).
\item \(\Cstep(a_j)\), a \emph{choice}. There are \(p\) rules \(b\in\FF\), each with one premise. Select one rule. The action sends rule \(b\) to \(b+a_j(g)\).
\end{itemize}
There are distinct formal goals \(D_0,\ldots,D_m\), all fixed by \(G\). Every premise at step \(j\) has goal \(D_j\), and the conclusion is \(D_{j-1}\). All these steps are weak. At \(D_m\) use a fixed closing rule or one fixed strict return to \(D_0\). A cut \(k\) is the layer of vertices labelled \(D_k\), including the initial and final layers. A state here means a proof vertex with its continuation.

\subsection*{A realization by implications}
Write \(D_j\) for the assertion \(\forall n\in\NN\ (A_j(n)\to Z)\), where \(Z\) is independent of \(n\). Take fresh predicate symbols \(X_{j,b}\). The context contains, for every indicated index, the universal closures in \(n\) of these formulas.
\[
\begin{array}{@{}lll@{}}
 \Sstep(a_j)& A_{j-1}(n)\to\displaystyle\bigvee_b X_{j,b}(n),
               &X_{j,b}(n)\to A_j(n),\\[2pt]
 \Cstep(a_j)& A_{j-1}(n)\to X_{j,b}(n),
               &X_{j,b}(n)\to A_j(n).
\end{array}
\]
The disjunction is an indexed family of cases. The \(p\) branches use separate occurrences of the premise \(D_j\), with no case assumption added to that premise. Permute its indices and rename the predicates together. At a split we continue separately inside each case. At a choice we select one of the displayed routes. A counterexample \(n\) passes to a premise with the same \(n\). To make the return, include
\[
 A_m(0)\to Z,\qquad \forall n\in\NN\ (A_m(n+1)\to A_0(n)).
\]
Now any challenge surviving the last layer returns with strictly smaller rank \(n\). For the closing version, supply \(D_m\) directly.

\ex{What is counted}
A case or choice is one specified derived rule, with its displayed premise occurrences. This fixes the proof language and the available factorizations. Proving a separate lemma before a case split or using an arbitrary new rule changes the problem. The lower bounds below concern this schedule, without any restriction to linear implementations of its states.

\nextsec{Intervals of a proof}{interval}
There is a second reading of the schedule. A world \(g\in G\) is chosen once. At \(\Sstep(a)\) the observer learns \(a(g)\). At \(\Cstep(a)\) the observer must report \(a(g)\). A deterministic observer starts in one state. It can update its state at every step. The step number is free. Updates and outputs use only the incoming state, the step number and any current reading. Later use of earlier data requires storing them. Count states reached on actual worlds. No linearity or symmetry is required.

Call the schedule \emph{feasible} if each requested form belongs to the span of the strictly earlier split forms. In a feasible schedule, for every choice at \(j\) define
\[
 \ell_j=\max\{\,i<j:a_j\in\Span(a_i,\ldots,a_{j-1})\,\}.
\]
Here earlier choices as well as splits count. Draw the half-open interval \([\ell_j,j)\). Write \(d_k\) for the number of intervals containing the cut \(k\).

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=2.02cm,y=1cm,font=\small]
\draw[semithick,ink] (0,0)--(5,0);
\foreach \k in {0,...,5}{
 \fill[ink] (\k,0) circle(1.6pt);
 \node[note] at (\k,-.3){\k};}
\foreach \j/\z in {1/x,2/y,4/{x+y}}{
 \node[ink,fill=shade,rounded corners=2pt,inner sep=3pt] at (\j, .43) {\(\mathsf{S}(\z)\)};}
\foreach \j/\z in {3/x,5/y}{
 \node[rust,fill=cream,rounded corners=2pt,inner sep=3pt] at (\j,.43) {\(\mathsf{C}(\z)\)};}
\draw[sea,line width=1.1pt] (1,.83)--(3,.83);
\draw[rust,line width=1.1pt] (3,1.33)--(5,1.33);
\foreach \x/\y/\c in {1/.83/sea,3/1.33/rust}{
 \fill[\c] (\x,\y) circle(2.4pt); \draw[\c,thick,fill=white] (\x+2,\y) circle(2.4pt);}
\node[note,anchor=east] at (-.39,-.3){cut \(k\)};
\node[note,anchor=east] at (-.39,-.82){kept form};
\node[note,anchor=east] at (-.39,-1.3){states};
\foreach \k/\lab/\v in {0/{-}/1,1/x/2,2/x/2,3/x/2,4/y/2,5/{-}/1}{
 \node[ink] at (\k,-.82){\(\lab\)}; \node[sea] at (\k,-1.3){\(\v\)};}
\end{tikzpicture}\par\captionof{figure}{Two independent forms \(x,y\) over \(\mathbb F_2\). The second interval starts at the first choice, since \(y=x+(x+y)\). No cut needs two bits. A state can keep \(x\) after reporting it and replace it by \(y\) at the next split.}\label{fig:intervals}\par\endgroup\medskip

\begin{theorem}[Forward observation]\label{t:width}
An equivariant proof exists if and only if the schedule is feasible. The same criterion holds for the observer. When it holds, the minimum at every cut \(k\) is
\[
 \boxed{\ \#\text{proof vertices at }k
       \ =\ \#\text{observer states at }k
       \ =\ p^{d_k}\ }\qquad\text{at the respective optima.}
\]
One proof and one observer attain these bounds simultaneously at all cuts. Thus the minimum total proof size is \(\sum_{k=0}^m p^{d_k}\), for either closing convention.
\end{theorem}

For computation, start just after cut \(k\) with span zero. Scan the remaining forms in order, adding each to the span. Count a unit only at a choice whose form increases the span. This counts \(d_k\), since such a choice has
\begin{equation}\label{eq:innov}
 a_j\notin \Span(a_{k+1},\ldots,a_{j-1})
 \quad\Longleftrightarrow\quad \ell_j\le k<j \qquad (j>k).
\end{equation}

\nextsec{A lower bound from one fixed world}{memory}
\subsection*{From a proof to an observer}
Consider a run of an equivariant proof along the cases labelled zero. At each choice \(j\), let \(b_j^0\) be the label chosen on this run. These constants belong to the description of the machine. Now follow the cases read from a world \(g\). At each cut the vertex reached is the translate by \(g\) of the vertex on the zero run. This holds at the root and is preserved by the two transition rules in \eqref{eq:eq}. At a choice the selected rule has label
\[
 b_j^0+a_j(g).
\]
Subtract \(b_j^0\) to obtain the required answer. The observer can store the current proof vertex alone. On this run it only visits histories arising from one world. This argument uses just the first traversal, even if the last step returns.

If a requested form lies outside the span of earlier split forms, there is a world annihilated by all those forms on which the request is nonzero. This world and zero have identical available readings. No deterministic observer can answer correctly on both. This proves necessity for both problems.

\subsection*{Worlds that must remain distinct}
Fix a feasible schedule and a cut \(k\). Let \(J\) consist of the \(d_k\) choices singled out in \eqref{eq:innov}. For each \(j\in J\), choose \(v_j\in G\) satisfying
\[
 a_i(v_j)=0\quad(k<i<j),\qquad a_j(v_j)=1 .
\]
Such a vector exists by linear separation. Consider the worlds
\begin{equation}\label{eq:packing}
 g_\lambda=\sum_{j\in J}\lambda_j v_j,\qquad
 \lambda\in\FF^{J}.
\end{equation}
For two coefficient lists take the first index \(j\) where they differ. The contributions of earlier indices cancel. The vectors belonging to later indices are invisible through step \(j\). The two worlds therefore agree on every split strictly between \(k\) and \(j\), but give different answers to request \(j\).

Starting in the same state at \(k\), a deterministic machine would follow the same transitions up to that request and issue the same answer. Thus the worlds in \eqref{eq:packing} are distinct and need \(p^{d_k}\) different states. This also bounds the number of proof vertices from below.

\ex{Why the order matters}
At the cut following the first two splits in Figure~\ref{fig:intervals}, both \(x\) and \(y\) remain to be reported. The intervening reading \(x+y\) cannot help with the first answer. It can help with the second. Counting all future requests ignores that reading. Giving all future readings at once ignores the deadline of the first answer. The construction above uses the actual order.

\nextsec{How to keep exactly enough information}{construction}
For \(j>k\) let \(U_{k,j}\) be the span of the split forms with \(k<i<j\). Say a subspace \(W\le G^*\) suffices at cut \(k\) if
\begin{equation}\label{eq:enough}
 a_j\in W+U_{k,j}\qquad\text{for every subsequent choice }j .
\end{equation}

\begin{lemma}\label{l:trim}
Every sufficient \(W\) contains a sufficient subspace \(M\) of dimension \(d_k\).
\end{lemma}
\begin{proof}
Scan the suffix as in \eqref{eq:innov}. At each counted choice \(j\) select \(w_j\in W\) with \(a_j-w_j\in U_{k,j}\). The vectors \(w_j\) are independent. Indeed \(w_j\) lies outside the span of all preceding suffix forms, since \(a_j-w_j\) lies inside. Each earlier \(w_i\) lies in that span, by its construction from \(a_i\) and earlier splits.

Let \(M\) be their span. Each counted choice satisfies \eqref{eq:enough} with \(M\). An uncounted choice is a combination of earlier suffix splits and choices. Substituting the expressions already obtained for the earlier choices proves \eqref{eq:enough} by induction.
\end{proof}

\subsection*{One construction for every cut}
Start with \(M_0=0\), sufficient by feasibility. At step \(j\) make the following update.
\[
 W_j=\begin{cases}
 M_{j-1}+\langle a_j\rangle & \text{at a split},\\
 M_{j-1} & \text{at a choice}.
 \end{cases}
\]
In the second case \(a_j\in M_{j-1}\) by \eqref{eq:enough}. In both cases \(W_j\) suffices at cut \(j\). Apply Lemma~\ref{l:trim} inside \(W_j\) to get \(M_j\). In particular we never recover a forgotten form without new information.

Use the dual \(M_j^*\) as the state set at cut \(j\), with \(g\) translating a state by evaluation at \(g\). At a choice a state \(s\in M_{j-1}^*\) selects \(s(a_j)\) and restricts to \(M_j\). At a split, fix a linear decomposition for \(u\in M_j\),
\[
 u=b(u)+c(u)a_j,\qquad b(u)\in M_{j-1},\quad c(u)\in\FF .
\]
Choose preimages of basis vectors and extend linearly. On branch \(t\) the next state sends \(u\) to \(s(b(u))+c(u)t\). This defines a transition on every formal branch, including a \(t\) contradicting earlier readings. Only consistent histories must represent evaluations at one world. Translating \(s\) by evaluation at \(g\) and \(t\) by \(a_j(g)\) adds exactly \(u(g)\) to the result.

Thus the transitions are equivariant. On a fixed world the states are restrictions of evaluation, so all are reachable by extension of linear functionals. Since \(M_m=0\), we may close or return to the unique initial vertex. This proves Theorem~\ref{t:width}.\hfill\(\square\)
\nextsec{A test travelling backwards}{back}
The forward observer reads values and produces answers. Now choose a linear test of the answers and ask for an equivalent test of the readings. Can its coefficients be produced as the proof is traversed backwards?

Let \(S,C\) be the positions of splits and choices. On a world \(g\) put \(x_i=a_i(g)\) for \(i\in S\) and \(y_j=a_j(g)\) for \(j\in C\). A \emph{dual observer} starts in one state at cut \(m\) and traverses the schedule in reverse. At a choice \(j\) it receives an arbitrary coefficient \(u_j\in\FF\). At a split \(i\) it must emit \(z_i\in\FF\) immediately. For every input \(u\) its output must satisfy
\begin{equation}\label{eq:dualgoal}
 \sum_{i\in S} z_i a_i+\sum_{j\in C}u_j a_j=0\quad\text{in }G^* .
\end{equation}
Equivalently, \(\sum_j u_j y_j=-\sum_i z_i x_i\) on every world. The sign places both terms on the same side of \eqref{eq:dualgoal}. The dual observer never sees \(g\). The step number is free. All retained information counts, including past emissions if used again. It must work even if the readings are dependent and several \(z\)'s are possible.

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[faint,dashed,thick] (6,1.5)--(6,-1.46);
\node[hd,fill=white] at (6,1.35) {cut \(k\)};
\node[hd] at (1.03,1.33) {Forward};
\node[hd] at (10.97,-1.29) {Backward};
\node[go,fill=shade,draw=sea] (s) at (6,.65) {\(s_k\)};
\node[go,fill=cream,draw=rust] (l) at (6,-.63) {\(\lambda_k\)};
\node[note] (x) at (1.1,.65) {earlier readings};
\node[note] (y) at (10.9,.65) {later answers};
\node[note] (u) at (10.9,-.63) {test of answers};
\node[note] (z) at (1.10,-.63) {test of readings};
\draw[branch] (x)--node[above=1pt] {\(x\)}(s);
\draw[branch] (s)--node[above=1pt] {\(y\)}(y);
\draw[flow,rust] (u)--node[below=1pt] {\(u\)}(l);
\draw[flow,rust] (l)--node[below=1pt] {\(z\)}(z);
\draw[muted,thin] (s)--(l);
\node[fill=white,text=ink,inner sep=1pt] at (6,0) {\(\lambda_k(s_k)\)};
\end{tikzpicture}\par\captionof{figure}{The same cut in opposite directions. Forward, a state \(s_k\) retains enough readings for future answers. Backward, a functional \(\lambda_k\) retains enough of the test for the earlier readings. Their pairing is the amount still to be accounted for at the cut.}\label{fig:back}\par\endgroup\medskip

\begin{theorem}[Dual observation]\label{t:dual}
The dual task is possible exactly for feasible schedules. Its minimum state count at cut \(k\), after processing positions \(m,\ldots,k+1\), is \(p^{d_k}\). There is a linear solution attaining all these minima. The lower bound allows arbitrary deterministic state updates and any correct choice among equivalent tests.
\end{theorem}

\ex{An example with a redundant reading}
In Figure~\ref{fig:intervals} use the same schedule over any prime field. The desired test is \(u_3 x+u_5 y\). On receiving \(u_5\) emit \(z_4=-u_5\) for the reading \(x+y\). After receiving \(u_3\), emit \(z_2=0\) and \(z_1=u_5-u_3\). At most one field element is retained. A test of the last answer alone has used the first reading and the fourth, skipping the direct reading of \(y\).

\nextsec{Two bounds on the return journey}{dualproof}
\subsection*{Testing by the last difference}
Run the dual observer twice on inputs differing only at position \(j\in C\), by one unit. Outputs at \(i>j\) agree because they have already been emitted. Subtracting \eqref{eq:dualgoal} for these runs expresses \(a_j\) using strictly earlier splits. Thus feasibility is necessary.

At cut \(k\) take \(J\) and the separating vectors \(v_j\in G\) from Section~\ref{memory}. Recall that \(a_j(v_j)=1\) and \(a_i(v_j)=0\) for \(k<i<j\). Vary the input weights on \(J\) freely, setting every other weight to zero. Suppose two of the \(p^{d_k}\) assignments lead to the same state at the cut.

Take the \emph{largest} index \(j\) at which the weights differ. All outputs at \(i>j\) agree by causality. All outputs at \(i\le k\) agree by the supposed merger and identical remaining inputs. Differences among the already emitted terms for \(k<i<j\) are allowed. Evaluate the difference of \eqref{eq:dualgoal} at \(v_j\). Every intervening term vanishes. Only the nonzero difference at \(j\) remains, a contradiction. The forward argument used the first difference. The reverse argument uses the last.

\subsection*{Passing a functional through a step}
The proof of Theorem~\ref{t:width} gave a linear observer on states \(s_i\in M_i^*\). At cut \(i\) use its dual state \(\lambda_i\in(M_i^*)^*\). Start with \(\lambda_m=0\). With \(A_i\) the state map, \(b_i\) a vector and \(c_i\) a functional, the update rules are
\[
\begin{array}{@{}lll@{}}
 &\text{forward}&\text{backward}\\
\midrule
 i\in S & s_i=A_i s_{i-1}+b_i x_i
         & \lambda_{i-1}=A_i^*\lambda_i,\quad z_i=-\lambda_i(b_i)\\[2pt]
 i\in C & s_i=A_i s_{i-1},\quad y_i=c_i(s_{i-1})
         & \lambda_{i-1}=A_i^*\lambda_i+u_i c_i .
\end{array}
\]
Here \(A_i^*\lambda=\lambda\circ A_i\). Substitution gives the local identity
\begin{equation}\label{eq:balance}
 \lambda_{i-1}(s_{i-1})-\lambda_i(s_i)=
 \begin{cases}
 z_i x_i&i\in S,\\
 u_i y_i&i\in C .
 \end{cases}
\end{equation}
Summing from \(m\) back to \(k+1\) leaves just \(\lambda_k(s_k)\). At \(k=0\) this is zero, proving \eqref{eq:dualgoal}. The dual spaces have \(p^{d_i}\) elements, as required.\hfill\(\square\)

For this constructed pair of machines, the pairing in \eqref{eq:balance} gives a precise sense in which a cut is observed from two sides. The forward state can change without affecting a particular test exactly by a vector in its kernel. Since the lower bound fills the dual state space at each cut, the full family of returning tests separates all forward states.

This construction uses the transposition principle \cite{tellegen}. Dual state spaces also occur in the theory of linear systems and group codes \cite{forney}. The last-difference argument applies even when the backward machine is free to choose its representative of a test nonlinearly.

\nextsec{Equal widths, different numbers of proofs}{counts}
Even when the minimum widths agree, the two directions need not admit the same number of strategies. We count labelled trees for one traversal, before merging equal continuations. A forward policy chooses a rule at every history of split labels, equivariantly. A backward policy chooses a coefficient at every history of received weights, satisfying \eqref{eq:dualgoal}. A policy has no additional private state in this count.

For a fixed list of forms, call a position \emph{independent} if its form increases the span of all preceding forms. It must be a split. At the other positions write \(R\) for a redundant split and \(C\) for a choice. We also use \(R,C\) for the corresponding index sets. Every such marking gives a feasible schedule, by induction on the prefix. Let \(R_{<j}\) count redundant splits before \(j\), and \(C_{>i}\) count choices after \(i\).

\begin{proposition}[Two counts]\label{p:counts}
For the numbers \(N_{\rm f}\) of equivariant forward policies and \(N_{\rm b}\) of winning backward policies,
\begin{equation}\label{eq:counts}
 \log_p N_{\rm f}=\sum_{j\in C} p^{R_{<j}},\qquad
 \log_p N_{\rm b}=\sum_{i\in R} p^{C_{>i}} .
\end{equation}
Reversing the word of dependent positions and exchanging \(R,C\), while leaving all forms in their original positions, interchanges the two counts.
\end{proposition}
\begin{proof}
Before choice \(j\) suppose \(s\) splits of rank \(r\) have occurred. Translation partitions the \(p^s\) formal histories into \(p^{s-r}\) orbits. Here \(s-r=R_{<j}\). Feasibility ensures every history stabilizer fixes the choice labels. One free label per orbit determines the entire response by \eqref{eq:section}. These choices are independent at successive stages because the histories record only split labels.

In reverse order, keep the sum of the terms in \eqref{eq:dualgoal} already processed. It must lie in the span of the remaining splits, by setting all remaining inputs to zero. This condition is sufficient. A choice adds an arbitrary multiple of an available form. At an independent split exactly one coefficient puts the sum in the earlier span. At a redundant split every coefficient does. Thus at each such split there are \(p\) choices for each of \(p^{C_{>i}}\) possible histories. This gives the second formula.

The stated involution takes the redundant splits before a choice to the choices after the corresponding redundant split. The exponents in \eqref{eq:counts} are interchanged.
\end{proof}

For \(\Sstep(x),\Cstep(x)\) there are \(p\) forward policies and one backward policy. The partner \(\Sstep(x),\Sstep(x)\) has the opposite counts. Summing over all markings of any fixed list therefore gives equal totals. The partner can have different widths. Width equality in Theorem~\ref{t:dual} compares the two directions on the \emph{same} schedule.

\ex{A finite check}
Over \(\mathbb F_2^2\) use all three nonzero forms and both step kinds, in lengths one through five. Among the \(9{,}330\) schedules, \(2{,}379\) are feasible. Direct enumeration gives unequal counts on \(1{,}710\) of them, yet \(17{,}703\) trees in each direction in total. The equality follows from the involution, independently of this check.
\nextsec{How the order changes the size of a proof}{orders}
For independent coordinates \(x_1,\ldots,x_n\), split on each coordinate once and make its choice once, after its split. The interval for a choice begins exactly at the corresponding split. A cut remembers precisely the coordinates that have been read but have not yet been used.

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=1.48cm,y=1cm,font=\small]
\foreach \dy/\name/\total in {0/{All cases first}/22,-2.6/{Alternating}/10}{
\begin{scope}[shift={(0,\dy)}]
 \node[hd,anchor=west] at (-1.07,.45) {\name};
 \draw[ink,semithick] (0,0)--(6,0);
 \foreach \i in {0,...,6}{\fill[ink] (\i,0) circle(1.7pt);}
 \node[note,anchor=east] at (-.39,-.75){states};
 \node[ink,font=\sffamily\bfseries] at (7.05,-.75){\total};
 \node[note] at (7.05,-.26){total};
\end{scope}}
\foreach \i/\col in {1/sea,2/rust,3/ink}{
 \draw[thick,\col] (\i,0) .. controls (\i,.95) and (\i+3,.95) .. (\i+3,0);
 \node[\col] at (\i,-.33){\(\mathsf S_{\i}\)}; \node[\col] at (\i+3,-.33){\(\mathsf C_{\i}\)};
 \draw[thick,\col] (2*\i-1,-2.6) .. controls (2*\i-1,-2.02) and (2*\i,-2.02) .. (2*\i,-2.6);
 \node[\col] at (2*\i-1,-2.93){\(\mathsf S_{\i}\)}; \node[\col] at (2*\i,-2.93){\(\mathsf C_{\i}\)};
}
\foreach \k/\a/\b in {0/1/1,1/2/2,2/4/1,3/8/2,4/4/1,5/2/2,6/1/1}{
 \node[ink] at (\k,-.75){\(\a\)};
 \node[ink] at (\k,-3.35){\(\b\)};}
\end{tikzpicture}\par\captionof{figure}{Two binary schedules on three coordinates. Each arc joins one split to its choice. The numbers below the cuts are minimum vertex counts. A column can stand for several vertices with the same goal.}\label{fig:orders}\par\endgroup\medskip

\begin{corollary}\label{cor:gap}
For \(p=2\), all splits followed by all choices require \(3\cdot 2^n-2\) vertices. Alternating a split with its choice requires \(3n+1\). Without equivariance either schedule requires exactly \(2n+1\) proof vertices.
\end{corollary}
\begin{proof}
In the first order the exponents are \(0,1,\ldots,n,n-1,\ldots,0\). In the second they alternate between zero and one. Sum their powers of two. Without symmetry take a single vertex at each layer and choose rule zero throughout. All layers are compulsory.
\end{proof}

In both optimal equivariant constructions there is just one orbit per layer, since translations act transitively on \(M_k^*\). The exponential separation concerns the number of vertices in the expanded proof graph. An orbit description can be much shorter. The number of inference stages in one traversal is the same in both orders.

\subsection*{A limit of the observer interpretation}
Return to the triangle in Figure~\ref{fig:tri}. A hidden permutation \(g\in S_3\) reveals first \(g(b)\), then \(g(c)\), for distinct vertices \(b,c\). Ask for the transported orientation. A deterministic observer knows the answer because two distinct images determine the permutation.

In the analogous proof take two splits with vertex-labelled cases and then choose an orientation. Every history of cases must have a continuation. In particular the history \((b,b)\) is allowed. The reflection fixing \(b\) fixes that history and hence its endpoint, by \eqref{eq:eq}. It exchanges the two orientations. No equivariant proof exists.

For linear schedules a choice of linear decomposition extended the update to every history. The triangle shows why an extension argument was needed.

\nextsec{Choosing a proof when its premises arrive}{timing}
Sharing vertices and choosing a proof to minimize its height are different tasks. Here all proofs are finite and acyclic. Fix the same ordered list of open premises and the same conclusion, with every premise used. In a proof \(\pi\), let \(d_{\pi i}\) be the longest path length from premise \(i\) to the conclusion. Use nonnegative integral lengths. For arrival heights \(x_i\in\NN\), let \(b_\pi\) be the height at zero arrival heights, including all closed work. Then
\[
 H_\pi(x)=\max\{b_\pi,\ \max_i(x_i+d_{\pi i})\},\qquad b_\pi\ge\max_i d_{\pi i}.
\]
This follows by following a longest path to its source. If two paths tie for the maximum, shortening just one leaves the height unchanged.

Let \(G\) permute input positions and act on finite nonempty families \(P,Q\) of reference and candidate proofs. Assume \(b_{g\pi}=b_\pi\) and \(d_{g\pi,gi}=d_{\pi i}\). We seek a selector \(s(x)\in Q\) such that \(s(gx)=g s(x)\) and
\[
 H_{s(x)}(x)\le\min_{\pi\in P}H_\pi(x)+r\qquad\text{for every }x .
\]
The selected object is a proof, even if several proofs have identical height functions.

For \(H\le G\) and an \(H\)-orbit \(O\) of inputs write \(D_{\pi O}=\max_{i\in O}d_{\pi i}\). Define
\begin{equation}\label{eq:deficit}
 \Delta_H(q,\pi)=\max\{0,\ b_q-b_\pi,\ \max_O(D_{qO}-D_{\pi O})\}.
\end{equation}

\begin{theorem}[Cost of a coherent selector]\label{t:time}
The least nonnegative overhead is
\[
 r_*=\max_{H\le G}\ \max_{\pi\in P}\ \min_{q\in Q^H}\Delta_H(q,\pi),
 \qquad\min\varnothing=+\infty .
\]
\end{theorem}
\begin{proof}
For fixed \(H,\pi\) set \(x_i=b_\pi-D_{\pi O}\) on each orbit \(O\). These are nonnegative heights fixed by \(H\), and \(H_\pi(x)=b_\pi\). The selected proof must be fixed by \(H\). Its height bound forces every difference in \eqref{eq:deficit} to be at most \(r\). This proves necessity, even if the test vector has a larger stabilizer.

Conversely, for a representative \(x\) of each orbit of height vectors take \(H=G_x\) and an optimal \(\pi\in P\) at \(x\). If \(r_*<\infty\), choose \(q\in Q^H\) realizing the inner minimum. Since \(x\) is constant on each \(H\)-orbit of inputs, the coordinate bounds in \eqref{eq:deficit} imply \(H_q(x)\le H_\pi(x)+r_*\). Extend by \eqref{eq:section}. The argument applies also to this infinite set of vectors, orbit by orbit.
\end{proof}
For the trivial group this gives finite tests for a cover of all arrival vectors. With symmetry one must test the actual fixed proofs.

\nextsec{What is lost by forgetting a proof}{limits}
\subsection*{A tie that costs an extra step}
Consider two interchangeable premises. There are two proofs interchanged by the symmetry, with distance vectors \((1,2)\) and \((2,1)\) and zero-input heights two. A third, fixed proof has vector \((3,3)\) and zero-input height three. Take \(P=Q\) to be these three proofs.

If \(x_1>x_2\), the first proof is optimal. If \(x_2>x_1\), its image is optimal. On the diagonal both short proofs tie, but neither can be chosen equivariantly. The third proof costs one extra step there. Thus \(r_*=1\). Removing the third proof leaves the optimal height function unchanged everywhere and makes coherent selection impossible.

\subsection*{Three different comparisons}
The distance in \eqref{eq:error} detects a failed implication by the mass of its counterexamples. The intervals in Theorems~\ref{t:width} and~\ref{t:dual} measure how much information must survive a cut in either direction. The directed difference \(\Delta_H\) in \eqref{eq:deficit} measures a worst delay over \(H\)-fixed inputs. Indeed its upper bound follows by taking maxima and equality for the positive part is attained at the test vector in Theorem~\ref{t:time}. The last two measurements depend on the admissible proofs. The truth table alone does not specify either of them.

\subsection*{Relation to earlier work}
Directed hypergraphs allow one to distinguish a derivation step from a choice of derivation and to count reuse \cite{hyper}. Size minimization for a strategy also depends on the states visited \cite{sparse}. We impose a specified group action on occurrences, rules and the chosen graph. The framework of automata with group actions provides related notions of states and orbits \cite{nominal}. Symmetry in proof complexity has also been studied for algebraic circuits in the Ideal Proof System \cite{ips}. Theorem~\ref{t:width} is a result about the derived rules of Section~\ref{schedule}.

At one cut the observer faces an instance of index coding with coded side information \cite{side}. A receiver at a later choice knows the intervening split values. The state at the cut is the common message. Those sets of available readings are nested. The packing in \eqref{eq:packing} gives mutually confusable worlds for these receivers. The successive choice of subspaces in Section~\ref{construction} realizes the cut bounds together. This is related to the use of state dimension in time-varying linear systems \cite{time}. Here the split readings may be dependent and the proof has to handle all formal cases.

\ex{Where linearity enters}
The first-difference argument uses worlds separating one request from earlier readings. The construction needs a space of representatives that can be updated at the next cut. The reverse argument needs a family of tests that can be added and separated. The next sections examine these requirements independently. In particular, Theorem~\ref{t:chain} treats transitive label sets with normal point stabilizers. Section~\ref{carry} separates minimizing each cut from minimizing their sum.

\nextsec{A cut in an arbitrary finite table}{tablecut}
Now take any nonempty finite set of worlds \(\Omega\) and any finite-valued maps \(f_i\) on it. Retain the order, meaning and timing of the split and choice steps in Section~\ref{interval}. A split reads \(f_i\), and a choice must report \(f_i\). Feasibility means that every choice is determined by the earlier split readings. It is necessary and sufficient, since we can store the entire prefix.

Let \(O_k\) be the fewest reachable observer states at cut \(k\), minimizing separately for this cut. Form a graph on the \emph{realized tuples of past split readings}. Join two tuples if they admit worlds which agree at all splits strictly between \(k\) and some future choice \(j\), but disagree at that choice.

\begin{proposition}[One cut]\label{p:onecut}
For a feasible table \(O_k\) is the chromatic number of this graph.
\end{proposition}
\begin{proof}
Equal states force equal outputs on equal future inputs up to each deadline. Conversely store the prefix until \(k\), replace it by a color, and store subsequent readings. The color and these readings determine the next answer, since otherwise two adjacent tuples would have the same color. This is the zero-error coloring argument of \cite{wits} with several deadlines.
\end{proof}

To test simultaneous attainment use partitions of the worlds. Start with one block. At a split refine by the reading and then coarsen arbitrarily. At a choice require a constant answer on each current block, then coarsen arbitrarily. These are exactly the possible state updates. A path through partitions of sizes \(O_k\) is therefore necessary and sufficient. It need not exist.

\subsection*{Quotient readings}
Let the worlds be a finite group \(G\), with \(f_i(g)=gK_i\) for normal subgroups \(K_i\). Put
\[
 P_k=\bigcap_{i\le k,\, i\in S}K_i,\qquad
 F_{k,j}=\bigcap_{k<i\le j}K_i,\qquad
 W_k=\prod_{j>k,\,j\in C}[F_{k,j-1}:F_{k,j}].
\]
Empty intersections mean \(G\). Feasibility is \(P_{j-1}\le K_j\) at every choice.
\begin{theorem}\label{t:cosetread}
For feasible quotient readings, \(O_k=W_k\).
\end{theorem}
\begin{proof}
The prefixes are \(G/P_k\). Refine them successively by cosets of \(P_k F_{k,j}\), starting with one block at \(j=k\). Two prefixes still together at \(j\) admit representatives agreeing at every step through \(j\) after the cut. First separation at a choice therefore witnesses adjacency. Conversely, take witnessing worlds and let \(j\) be their first difference in the suffix. It is a choice. Their relative element lies in \(F_{k,j-1}\setminus K_j\). Since \(P_k\cap F_{k,j-1}\le K_j\) by feasibility,
\[
 F_{k,j-1}\cap(P_k F_{k,j})=(F_{k,j-1}\cap P_k)F_{k,j}\le K_j.
\]
Thus the two prefixes first separate at \(j\).

Each split gives a disjoint union of isomorphic subgraphs. Each choice joins all distinct children, multiplying the number of colors by
\([P_k F_{k,j-1}:P_k F_{k,j}]=[F_{k,j-1}:F_{k,j}]\)
by the same inclusion. Terminal blocks need one color.
\end{proof}

\nextsec{Exactly when a proof can keep up}{normalproof}
Keep the normal quotient readings of Section~\ref{tablecut}. At step \(i\) use \(G/K_i\) for the case labels or rule labels, with left translation. All formal case histories must be handled. Keep the fixed goals and closing conventions of Section~\ref{schedule}. Write \(E_k\) for the least number of vertices of an equivariant proof at cut \(k\).

\begin{theorem}[Stabilizers along a proof]\label{t:chain}
Feasibility is equivalent to existence of an equivariant proof. A vector of upper bounds \(b_i\) on all widths is attainable exactly when there are subgroups \(H_i\le G\), with \(H_0=H_m=G\) and \([G:H_i]\le b_i\), such that
\begin{equation}\label{eq:hchain}
\begin{array}{lll}
 i\in S & H_{i-1}\cap K_i\le H_i,\\
 i\in C & H_{i-1}\le K_i,\qquad H_{i-1}\le H_i .
\end{array}
\end{equation}
For a feasible schedule the separate minimum is
\begin{equation}\label{eq:oneh}
 E_k=\min_H [G:H],\qquad
 P_k\le H,\qquad
 H\cap\bigcap_{k<i<j,\, i\in S}K_i\le K_j
 \quad(j>k,\ j\in C).
\end{equation}
In particular \(O_k\le E_k\). The \(H_i\) need not be normal.
\end{theorem}
\begin{proof}
Follow the reference path using the identity coset at each split. Let \(H_i\) stabilize its vertex at cut \(i\). At a split the stabilizer of the vertex and case must fix the child. At a choice the stabilizer fixes the rule and child. Every rule label has stabilizer \(K_i\) by normality. This proves \eqref{eq:hchain}, and the orbit fits the width bound. We can increase the last subgroup to \(G\).

Conversely put one orbit \(G/H_i\) at each cut. At a choice project \(gH_{i-1}\) to the rule \(gK_i\) and child \(gH_i\). At a split use representatives \((H_{i-1},aK_i)\) for the orbits of state and input pairs, including \(a=1\) for the reference pair. Each pair has stabilizer \(H_{i-1}\cap K_i\). Send each representative to \(H_i\) and translate. This is well defined on every pair, including inconsistent readings. Along a world \(g\) it reaches \(gH_i\), so all these states occur and the choices report the observations. This also proves the inequality.

The conditions imply \(P_i\le H_i\) by induction, hence feasibility. Conversely take \(H_i=P_i\), increasing the last to \(G\). For one cut, propagating the required inclusions forward from \(H_k\) gives exactly the constraints in \eqref{eq:oneh}. They suffice by using \(P_i\) before the cut, \(H\) there, and intersecting with subsequent split kernels, finally releasing the last state. At \(k=m\) take \(H=G\).
\end{proof}

To test simultaneous equality with the observer, set \(b_i=W_i\) in \eqref{eq:hchain}.

\ex{Lifting a prescribed observer}
With one final state, an observer lifts, preserving its state identifications on real histories, exactly when each partition \(g\mapsto s_i(g)\) is invariant under left translation. Necessity follows by translating the reference run. For sufficiency, each partition is then into left cosets of the subgroup fixing the identity block. Determinism on real histories gives \eqref{eq:hchain}. The orbit construction above realizes exactly these partitions.

Over \(\mathbb F_3^2\) take \(\Sstep(x),\Sstep(y),\Cstep(x),\Sstep(x),\Cstep(y)\). Store successively \(x,(x,y),y+x^2,y\), then forget. This is optimal at every cut by Theorem~\ref{t:width}. Yet \((0,0),(1,2)\) agree after the first choice and differ after translating both worlds by \((1,0)\). This optimal observer does not lift. A different one does, by retaining \(y\) instead of \(y+x^2\).

\nextsec{Moving additive tests backwards}{abeliantests}
For an arbitrary finite table, a test of a label is a function of that label. Its pullback to worlds is always defined. To emit tests separately at earlier readings we need a rule for combining them. We first study addition in \(\mathbb Q/\mathbb Z\), the torsion subgroup of the circle.

At each step let \(L_i\) be a finite subgroup of functions \(\Omega\to\mathbb Q/\mathbb Z\) factoring through \(f_i\). The functions are already pulled back to the same worlds. In reverse order a choice receives any \(u_j\in L_j\), independently, and a split emits \(z_i\in L_i\) immediately. Require
\begin{equation}\label{eq:testsum}
 \sum_{i\in S}z_i+\sum_{j\in C}u_j=0
 \qquad\text{as functions on }\Omega .
\end{equation}
All machines are deterministic. Write \(D_k\) for the minimum number of states after the suffix beyond \(k\) has been processed. For \(0\le t\le i\le m\), put
\[
 M_{t,i}=\sum_{t<r\le i}L_r,\qquad B_i=M_{0,i},\qquad
 V_k=\prod_{j>k,\,j\in C}[M_{k,j}:M_{k,j-1}].
\]

\begin{theorem}[Additive tests]\label{t:add}
The reverse task is feasible exactly when
\begin{equation}\label{eq:addfeas}
 L_j\ \le\ \sum_{i<j,\,i\in S} L_i\qquad(j\in C).
\end{equation}
Then \(D_k=V_k\) and one reverse machine attains these widths simultaneously. No homomorphism condition is imposed on the machine.
\end{theorem}

\subsection*{Necessity and the lower bound}
Vary a single input \(u_j\) by an arbitrary element of \(L_j\). The already emitted \(z_i\) at \(i>j\) cannot change. Subtraction proves \eqref{eq:addfeas}.

For each choice \(j>k\), take one element of \(L_j\) per coset of \(M_{k,j-1}\) in \(M_{k,j}\). Vary the inputs over these representatives and set the other inputs to zero. Suppose two such lists meet in one state at \(k\). At the last differing index \(j\), the difference of inputs lies outside \(M_{k,j-1}\). All differences strictly between \(k\) and \(j\) lie in this subgroup. The terms after \(j\) agree by causality and those through \(k\) by the merger. This contradicts \eqref{eq:testsum}. Thus \(D_k\ge V_k\).

\ex{Finite abelian groups}
For a finite abelian \(G\), take all characters of each quotient \(G/K_i\), written additively. Then \(L_i=K_i^\perp\) in \(\widehat G\). Character extension and separation give \(M_{k,j}=F_{k,j}^\perp\) and \(|F^\perp|=[G:F]\) \cite{conrad}. Consequently \eqref{eq:addfeas} is ordinary feasibility and \(V_k=W_k\). For a scalar form over \(\FF\), the tests are \(g\mapsto u a_i(g)/p\bmod 1\), so \eqref{eq:testsum} reduces to \eqref{eq:dualgoal}. This identification uses the specified character tests.

Our reverse task chooses any valid representation of a test on the actual worlds, one coefficient at a time. In group-code duality \cite{forney}, one compares the state spaces of a code and its orthogonal code. Here an observer need not reject impossible input strings. A proof has to act even on these strings, and a reverse machine can choose representatives nonlinearly.

\nextsec{A simultaneous reverse construction}{flag}
We finish Theorem~\ref{t:add}. Instead of taking transposes we choose representatives compatible with a nested sequence of subgroups. For a set \(R\), let \(n_M(R)\) count the cosets of \(M\) met by \(R\).

\begin{lemma}[Compatible representatives]\label{l:flag}
Let \(B,L\) be subgroups of a finite abelian group. Given a chain of subgroups \(M\le B\), one can choose a representative in \(B\) of each class in \((B+L)/L\) so that classes equal modulo \(M+L\) have representatives equal modulo \(M\), simultaneously for the whole chain.
\end{lemma}
\begin{proof}
Include \(B\) and \(0\) in the chain. Start at \(B\) with the single coset \(B\). Suppose a block modulo \(M+L\) has been assigned a coset \(b+M\) projecting onto that block. At the next finer level \(M'\le M\), every subblock modulo \(M'+L\) has a representative \(b'\in b+M\). Assign \(b'+M'\) to it. At level zero the assignments are single elements. Conversely equal representatives modulo \(M\) always project to the same block modulo \(M+L\).
\end{proof}

\subsection*{Keeping the unaccounted sum}
At cut \(i\) let the state be the sum of the terms of \eqref{eq:testsum} already processed. Start with \(R_m=\{0\}\), where \(R_i\subseteq B_i\) denotes the set of reachable sums. Maintain for every \(0\le t\le i\)
\begin{equation}\label{eq:profile}
 n_{M_{t,i}}(R_i)=
 \prod_{j>i,\,j\in C}[M_{t,j}:M_{t,j-1}].
\end{equation}
This holds at \(m\). Write \(M=M_{t,i-1}\) for \(t<i\).

At a choice \(R_{i-1}=R_i+L_i\) lies in \(B_{i-1}\) by feasibility. Each occupied class modulo \(M+L_i\) now contributes all its \(M\)-classes. Thus
\[
 n_M(R_{i-1})=[M+L_i:M]\,n_{M+L_i}(R_i).
\]
This gives the new factor in \eqref{eq:profile}.

At a split, apply Lemma~\ref{l:flag} with \(B=B_{i-1}\), \(L=L_i\) and the nested \(M_{t,i-1}\). For the current state \(r\in B_i\) take the chosen representative \(b\in B_{i-1}\) of \(r+L_i\), emit \(b-r\) and retain \(b\). Then
\[
 n_M(R_{i-1})=n_{M+L_i}(R_i)
\]
for every \(t<i\). This preserves \eqref{eq:profile} since \(i\) is a split.

At cut zero the sum belongs to \(B_0=0\), proving correctness. Taking \(t=i\) in \eqref{eq:profile} gives \(|R_i|=V_i\) at all cuts.\hfill\(\square\)

In particular \(O_k=D_k=W_k\) separately at each cut of every feasible finite abelian quotient schedule. The construction gives simultaneous attainment for the reverse observer. A forward observer may have to make a tradeoff.

\nextsec{When three widths always agree}{exponent}
An abelian group may lack the complements available in vector spaces. Its exponent is the least positive integer annihilating all its elements.

\subsection*{A world with four values}
Let \(G=\mathbb Z/4\). Read \(g\), then \(g\bmod 2\), then request \(g\). After the first step the forward observer can keep the high bit of the representative \(0,1,2,3\). One state cannot distinguish \(0\) from \(2\) at the deadline. For the reverse observer take \(u\) modulo four at the request. At the parity split emit \(-\lfloor u/2\rfloor\) modulo two, then emit \(-(u\bmod 2)\) modulo four. The balance is \(u-2\lfloor u/2\rfloor-(u\bmod 2)=0\).

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \t in {0,6.05}{
 \begin{scope}[xshift=\t cm]
 \draw[rounded corners=4pt,fill=shade,draw=sea] (-2.15,.22) rectangle (-.15,1.16);
 \draw[rounded corners=4pt,fill=cream,draw=rust] (.15,.22) rectangle (2.15,1.16);
 \foreach \x in {-1.6,-.7,.7,1.6} {\draw[draw=ink,fill=white] (\x,.69) circle (.3);}
 \end{scope}}
\node[hd] at (0,1.52) {Keep the high bit};
\node[hd] at (6.05,1.52) {The unique two-coset partition};
\foreach \x/\y in {-1.6/0,-.7/1,.7/2,1.6/3,4.45/0,5.35/2,6.75/1,7.65/3} {\node[ink] at (\x,.69) {\(\y\)};}
\node[note] at (0,-.14) {Parity separates each pair.};
\node[note] at (6.05,-.14) {Parity is constant on each pair.};
\end{tikzpicture}\par\captionof{figure}{Both partitions have two blocks. Translation by one fails to preserve the left partition. The right partition is preserved and loses precisely the distinction needed later.}\label{fig:cyclic}\par\endgroup\medskip

At this cut \eqref{eq:oneh} requires \(H\cap\{0,2\}=\{0\}\). Only the trivial subgroup works. Thus \(O_1=D_1=2\) and \(E_1=4\). The very same table admits equality if its four labels are acted on by independent bit flips instead. The chosen action matters.

\begin{theorem}[Universal equality]\label{t:sqfree}
Fix a finite abelian group \(G\). Use all quotient readings with translation actions and their full character tests. The three minima agree at every cut, with simultaneous attainment in each model, for \emph{all} feasible schedules if and only if the exponent of \(G\) is square-free.
\end{theorem}
\begin{proof}
For square-free exponent the primary components are vector spaces over their prime fields. Every kernel is the product of its component subspaces. Choose coordinates in each quotient component and replace its step by consecutive scalar steps of the same kind. On that component Theorem~\ref{t:width} gives an optimal proof and observer. Group each block back into one step. A split takes the tuple of case labels, and a choice reports the tuple determined by its entering state. Intermediate states are internal to this update. Equivariance holds for the entire tuple. At the original cuts the factors in \(W_k\) telescope over each block. Taking products over primes multiplies the widths and yields \(W_k\). Theorem~\ref{t:add} handles the reverse direction.

If \(p^2\) divides the exponent, the structure theorem gives a quotient \(\mathbb Z/p^2\). Read that quotient, read its reduction modulo \(p\), then request the quotient. At the first cut \(W_1=p\). A candidate \(H\) contains the kernel of the quotient map. Its image must intersect \(p\mathbb Z/p^2\) trivially, so is trivial. Hence \(E_1=p^2\).
\end{proof}

The order of \(G\) may contain repeated prime factors. In particular vector spaces over any finite field are covered. For scalar readings over \(\mathbb F_q\) every nontrivial index in \(W_k\) is \(q\), yielding \(q^{d_k}\) with spans computed over \(\mathbb F_q\).

\nextsec{Separate minima can be incompatible}{carry}
Consider the group of \(32\) worlds
\[
 G=\{(a,b,c)\in(\mathbb Z/4)^3:a+b+c\equiv0\pmod 2\}.
\]
Read \(a,b,c\) in order, then request \(y=(a+b+c)/2\bmod 2\). This is a homomorphism since the sum belongs to the even subgroup of \(\mathbb Z/4\). Use representatives \(0,1,2,3\) in floors and ceilings.

\begin{proposition}\label{p:carry}
The separate forward minima are \((1,2,2,2,1)\). No one forward observer attains them all. Counting the two endpoint layers, the minimum total numbers of states or vertices are as follows.
\end{proposition}
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Model & An optimal width sequence & Total \\
\midrule
Reverse observer & \(1,2,2,2,1\) & 8\\
Forward observer & \(1,2,4,2,1\) or \(1,4,2,2,1\) & 10\\
Equivariant proof & \(1,4,4,2,1\) & 12\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
Changing an already read coordinate by two flips \(y\) without affecting future reads. Two states are necessary at every interior cut. In reverse retain the input bit \(u\) and emit \(-u\bmod4\) at each reading. The sum of the three emitted tests cancels \(u y/2\) modulo one.

Forward, retain \(\lfloor a/2\rfloor\), then \(r=2\lfloor a/2\rfloor+b\bmod4\). At the third reading the missing low bit of \(a\) is \((r+c)\bmod2\), so \(y\) is determined. Alternatively retain \(a\), then just \(\lceil(a+b)/2\rceil\bmod2\), adding \(\lfloor c/2\rfloor\bmod2\) at the last reading. These prove the separate minima.

If the first cut uses fewer than four states, some even \(e\) and odd \(o\) have merged, since values of equal parity cannot merge. For each \(b\), the resulting second state must answer on both \(c=0,1\), using whichever of \(e,o\) gives an even sum. Put \(s=e/2\bmod2,\ t=(o+1)/2\bmod2\). As \(b\) runs from zero through three the two required answers are
\[
 (s,t),\quad (t,1-s),\quad(1-s,1-t),\quad(1-t,s).
\]
These are all four binary pairs. The second cut needs four states, giving the forward total.

For a proof, the stabilizer after the first read has trivial image in the \(a\)-coordinate. Otherwise its image contains \(2\) and it contains \((2,0,0)\) since it contains the first prefix kernel. After two reads its image under \(a+b\) must likewise vanish, or it contains a world with sum \(a+b=2\) and \(c=0\). Both violations contradict \eqref{eq:oneh}. The kernels of \(a\), \(a+b\) and \(y\) satisfy \eqref{eq:hchain}. Thus the indicated widths are attained even when all formal histories must be handled.
\end{proof}

In this example a joint strategy in the forward direction costs two states more in total than the sum of its separate lower bounds. Requiring a translation action on the proof costs two more. One reverse machine attains the total of eight. There is no discrepancy between the two observation minima at any single cut.

\nextsec{Which finite worlds realize the tests?}{evaluation}
A finite logic can have a family of observations without a specified symmetry. Here is a criterion using only its worlds and its tests.

Fix a finite menu of maps \(f_i\) and finite additive test groups \(L_i\) as in Section~\ref{abeliantests}. Require that tests in \(L_i\) separate the realized labels of \(f_i\). Set \(L=\sum_i L_i\) and define
\[
 e:\Omega\longrightarrow\widehat L,\qquad e(w)(\lambda)=\lambda(w).
\]
A schedule may repeat any menu entry. The backwards task uses exactly the specified tests, with equality on the original worlds.

\begin{theorem}[Realization of tests]\label{t:real}
The following conditions are equivalent.
\begin{enumerate}
\item Every character of \(L\) is realized by some world.
\item For every schedule, forward and reverse feasibility coincide, and for feasible schedules \(O_k=D_k\) at each cut separately.
\end{enumerate}
It suffices to compare one cut of one schedule, reading the whole menu and then requesting it again.
\end{theorem}
\begin{proof}
If \(e\) is onto, worlds with equal evaluations are interchangeable. On \(\widehat L\), the fibers of \(f_i\) are exactly cosets of the annihilator of \(L_i\), by separation and factorization. After relabelling, the observations are quotient maps and their full character groups are \(L_i\) by finite biduality. Apply Theorems~\ref{t:cosetread} and~\ref{t:add}.

For the repeated menu the middle cut needs \(|e(\Omega)|\) forward states, since exactly that many answer tuples must be recovered with no further readings. In reverse it needs \(|L|\) states by Theorem~\ref{t:add}, since the indices telescope. Both tasks are feasible. Equality forces surjectivity since \(|\widehat L|=|L|\).
\end{proof}

\ex{Three worlds}
On \(00,10,01\) take the two coordinate readings and the test groups generated by \(x/2,y/2\) modulo one. Reading both bits and then reporting both needs three forward states at the middle cut. The reverse task needs four. The missing world \(11\) is the missing character.

\ex{When a test needs both readings at once}
On the full Boolean square read \(x,y\), then request \(xy\), with one binary test generator per label. The observer can answer. The test \(xy/2\) is not a sum of separate tests of \(x\) and \(y\), since its alternating sum around the square is \(1/2\) modulo one. It does pull back to a predicate of the pair. This distinguishes the unrestricted pullback of Section~\ref{incidence} from the additive online task of Section~\ref{abeliantests}.

The evaluation criterion concerns observation. To count proof vertices one must specify how the group acts on the rules and premise occurrences. When evaluation is onto, the quotient labels carry a natural translation action. Theorem~\ref{t:chain} tests simultaneous widths for that action, while Theorem~\ref{t:sqfree} concerns the larger menu of all quotients.

\clearpage
\lasthead{Scope and provenance}
The directed error in Section~\ref{imp} comes from \cite{logic}. Section~\ref{incidence} uses the observer and wall of \cite{centers,cayley}. In \cite{moving} the observer travels between stations. Here we prescribe the order and count retained states. Earlier working notes on local inference, transport of witnesses and proof sharing motivated Sections~\ref{typed}, \ref{sym} and~\ref{timing}. We derive all results needed from those notes. The finite checks play no part in the proofs.

Mingli Yuan proposed treating implication as motion and connecting recursive refutation with local transport, global symmetry and dual observation. The earlier finite-logic work and research notes arose from his collaboration with OpenAI Codex. At his request Codex developed the graph model, drafted the arguments, examples, text and figure code, tested finite cases and examined the role of linearity in Sections~19--25. The text is primarily AI-generated.

\begingroup\small
\phantomsection
\endgroup
\end{document}